\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\N}{\mathbb N}

\newcommand{\Prb}{\mathbb P}
\newcommand{\Hs}{\mathcal H}

\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\dimP}{\dim_{\mathrm P}}
\newcommand{\dl}{\underline{\dim}_{\mathrm B}}
\newcommand{\du}{\overline{\dim}_{\mathrm B}}

\newcommand{\eps}{\varepsilon}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\e}{\mathrm e}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Finite but unbounded coding multiplicities for three similarities}}
\newcommand{\A}{\mathcal A}
\newcommand{\Nn}{\mathbb N_0}
\newcommand{\Sig}{\Sigma}

\newcommand{\Om}{\Omega}
\newcommand{\markd}{{*}}

\title{\vspace{-8mm}Finite but unbounded coding multiplicities\\for three similarities}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\newcommand{\F}{\texttt{FiniteCodings}}

\newcommand{\indN}{\mathbb N_0}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\begin{document}
\maketitle
\begin{abstract}
We construct three increasing similarities of the line, with a common
contraction ratio, for which every point has finitely many codings but
there is no uniform bound. This answers Question~5.1 of Simon and Xiao
in the negative. For every positive integer $m$, the set of points with
exactly $m$ codings has full Hausdorff dimension in the attractor. We
can also prescribe, up to constant factors, the maximum number of
level-$n$ cylinders through a point, throughout a class of growth rates
ranging from arbitrarily slow divergence to nearly linear growth.
The construction uses a binary translation series. A Fourier estimate
bounds the size of a deterministic list of possible initial segments
of control differences for a random series. A second test reduces each difference
to at most two nonzero entries. The cylinder count then equals one plus
the clique number of a finite distance graph. In a second construction
every fibre is at most countable, and we independently prescribe the
Hausdorff and packing dimensions of the set of points with infinitely
many codings, subject to their order.
\end{abstract}
{\small\setcounter{tocdepth}{1}\tableofcontents\par}

\section{The question and the examples}

Given a finite system of contracting similarities $f_a$ of the line, write
$K$ for its attractor, $\Sig=\A^{\Nn}$ for its address space and
$\pi$ for the coding map. The multiplicity of $x\in K$ is
$|\pi^{-1}(x)|$. Simon and Xiao \cite[Question~5.1]{SX} ask whether
pointwise finiteness of this multiplicity forces its boundedness. They
prove this implication when the critical set
\[
    \bigcup_{a\ne b} f_a(K)\cap f_b(K)
\]
is finite \cite[Theorem~1.2]{SX}. Our examples have a critical set of
full Hausdorff dimension. The statistics of exact multiplicity in
systems with complete overlaps have been studied, for instance, by
Dajani, Jiang, Kong, Li and Xi \cite{DJKLX}. There are no coincident
finite compositions in the examples below.

Let $\A=\{0,1,\markd\}$. Fix a binary sequence $R_i$, $i\ge 1$, and put
\begin{equation}\label{eq:ifs}
 R(z)=\sum_{i\ge1}R_i z^i,\qquad
 f_0(x)=\lambda x,\quad f_1(x)=1+\lambda x,\quad
 f_{\markd}(x)=R(\lambda)+\lambda x .
\end{equation}
Write $\nu$ for the image of the uniform Bernoulli law and
$s=\log 3/\log(1/\lambda)$. Define
\[
 K_m=\{x\in K:|\pi^{-1}(x)|=m\},\qquad
 M_n=\max_{x\in K}\#\{w\in\A^n:x\in f_w(K)\}.
\]
Here $f_w$ denotes composition in written order, the first letter
outermost. The count $M_n$ is for exact membership in cylinders.
No thickening or convex hull is taken.

\begin{thm}\label{t:main}
There is a binary sequence $R$ for which, for Lebesgue almost every
$0<\lambda<1/7$, the system \eqref{eq:ifs} has all of the following
properties.
\begin{enumerate}
\item Every point has finitely many codings.
\item For every $m\ge1$ there is a compact subset of $K_m$ of Hausdorff
dimension $s$. For $m\ge2$ one can choose it inside
$f_0(K)\cap f_{\markd}(K)$.
\item $\nu(K_1)=1$, $\dimH\nu=\dimH K=s$, and $\Hs^s(K)=0$.
\end{enumerate}
Three is the smallest possible alphabet size for finite unbounded
multiplicity, even allowing unequal ratios and orientation reversals.
\end{thm}

\begin{thm}\label{t:growth}
Let $g:[1,\infty)\to[1,\infty)$ be such that $g(t)$ and $t/g(t)$
are nondecreasing and both tend to infinity. One can choose $R$ in
Theorem~\ref{t:main} so that, for the same set of parameters,
\[
                         M_n\asymp g(n).
\]
The comparison constants can be taken absolute for sufficiently
large $n$ depending on $g$. In particular every power
$n^\alpha$, $0<\alpha<1$, is available.
\end{thm}

For example, one may take $g(t)=1+\log t$ or $g(t)=t/(1+\log t)$.
All logarithms are natural unless a base is indicated. The same mask
$R$ works simultaneously for all the conclusions for the chosen $g$.
On a compact interval $[a,b]\subset(0,1/7)$ the exceptional parameters
have packing dimension at most $\log 7/\log(1/b)$.
We will use the following more precise version of the counting assertion.
Put $R_i=0$ for $i\le0$. Join two distinct positions $i,j\in[0,n)$
in a graph $\Gamma_n$ when $R_{|i-j|}=0$. Then
\begin{equation}\label{eq:omega}
                         M_n=1+\omega(\Gamma_n),
\end{equation}
where $\omega$ denotes clique number. In particular a large finite
multiplicity can occur with all the branching positions widely spaced.

For a second construction write $K_{\aleph_0}$ for the set of points
with countably infinitely many codings.

\begin{thm}\label{t:infinite}
For any $0\le\alpha\le\beta\le1$ there is a binary sequence $R$
such that for Lebesgue almost every $0<\lambda<1/7$ every fibre of
\eqref{eq:ifs} is at most countable, and
\[
                 \dimH K_{\aleph_0}=\alpha s,\qquad
                 \dimP K_{\aleph_0}=\beta s .
\]
Both dimensions are attained on one compact subset of cardinality
continuum. Every infinite fibre has a unique accumulation point.
Conclusions (2) and (3) of Theorem~\ref{t:main} still hold.
\end{thm}

The proof first works entirely with formal power series. We describe
the required properties of $R$, prove their simultaneous existence,
and then compute the fibres. Only at the end do we choose the real
contraction ratio and estimate dimensions.

\section{A mask for the translation}\label{s:mask}

Fix $g$ as in Theorem~\ref{t:growth}. For $i\ge1$ let $L(i)$ be the least power of two at least
$\max(4,i/g(i))$. It is nondecreasing and tends to infinity. Set
\[
           P=\{i\ge1:L(i)\mid i\}.
\]
The set $P$ is contained in $4\N$ and has density zero. Indeed, for
each fixed power of two, all but finitely many members of $P$ are
divisible by that power. At level $n$ every positive multiple of $L(n)$
up to $n$ belongs to $P$. On the other hand, if $p<q<r$ and
$r-p,r-q\in P$, then
\begin{equation}\label{eq:third}
                     L(r-q)\mid q-p .
\end{equation}
This follows by divisibility of the two powers of two. Thus a set
whose positive differences lie in $P$ cannot be infinite.

An address $X$ supplies two binary strings $u_i(X),v_i(X)$ by
\[
      0\mapsto(0,0),\qquad 1\mapsto(1,0),\qquad
      \markd\mapsto(0,1).
\]
Call $v$ the control string. The formal output is
\[
   \Pi(X)=U_X+RV_X,\qquad
   U_X(z)=\sum_{i\ge0}u_i(X)z^i,\quad V_X(z)=\sum_{i\ge0}v_i(X)z^i .
\]
Its evaluation at $\lambda$ equals $\pi(X)$.
For a real sequence $b=(b_j)_{j\ge0}$ put
$(R*b)_i=\sum_{j=0}^i R_{i-j}b_j$.

We also give a finite version of the sparsity implication below.
Fix any nondecreasing $a:[1,\infty)\to[1,\infty)$ tending to infinity,
as slowly as desired. Replacing $a(x)$ by $\min(a(x),1+\log(1+\log x))$ only
strengthens the conclusion, so assume $a(x)\le1+\log(1+\log x)$.

\begin{prop}\label{p:mask}
There is a binary sequence $R$ with the following properties.
\begin{enumerate}
\item[(i)] On the positive multiples of four its zeros are exactly $P$.
The ones have natural density one in $\N$.
\item[(ii)] For every finite set $A\subset\Nn$ and $q\in\Nn\setminus A$
there are arbitrarily large $n$ with
\[
               R_{n-q}=0,\qquad R_{n-p}=1\quad(p\in A).
\]
\item[(iii)] Simultaneously for all $b\in\{-1,0,1\}^{\Nn}$,
\begin{equation}\label{eq:thin}
           \|R*b\|_\infty\le1
           \quad\Longrightarrow\quad
           \#\{j:b_j\ne0\}\le2 .
\end{equation}
More precisely, for all sufficiently large $n$ and every ternary $b$,
\begin{equation}\label{eq:finite}
    |(R*b)_i|\le1\quad(0\le i<n)
    \ \Longrightarrow\
    \#\{j<n-2a(n)\log n:b_j\ne0\}\le2 .
\end{equation}
\end{enumerate}
\end{prop}

We fix the multiples of four as in (i). At all other positive positions
choose the entries independently, with
\[
                  \Prb(R_i=0)=p_i=\frac1{2+a(i^{1/3})^{1/4}}.
\]
Since $p_i\to0$, the expected fraction of zeros tends to zero.
The variance of their count in the first $n$ positions is at most $n$.
Chebyshev's inequality along the squares and monotonicity of the
count between successive squares give (i) almost surely.
For (ii), restrict to $n>\max(A\cup\{q\})$ with $4\nmid n-q$
and remove the sets $P+p$, $p\in A$. There is still a positive lower
density of choices. Greedily retaining positions spaced by more than
$\max(A\cup\{q\})$ preserves positive lower density and gives independent
trials. Their success probabilities are at least $c_A/\log(n+4)$,
so infinitely many succeed almost surely. There are only countably many
such requirements.

Here and below a ternary string has entries in $\{-1,0,1\}$.
For (iii), the string $b$ might depend on the entire realisation of $R$.
We will first show that all possible initial strings can be found in
a deterministic list whose size is small compared with the cost of
passing a second, local test.

\section{A deterministic list from Fourier samples}\label{s:list}

Take $N\to\infty$ through powers of two and put
\[
        r=N^{-1/N},\qquad R_{<N}(z)=\sum_{j=0}^{N-1}R_j z^j,\qquad
        \Om_N=\{\zeta\in\mathbb C:\zeta^N=1\}.
\]
The exceptional frequencies are
\[
             E_N(R)=\{\zeta\in\Om_N:|R_{<N}(r\zeta)|\le N^{1/4}\}.
\]

\begin{lem}\label{l:freq}
Almost surely, for all sufficiently large dyadic $N$,
\[
                          |E_N(R)|\le N^{7/8}.
\]
\end{lem}
\begin{proof}
Fix $\zeta\in\Om_N$. Among $1\le j\le N/\log N$ with $4\nmid j$ at least
a fixed positive fraction have $r^j\zeta^j$ projecting to values
$\ge c>0$ in the same one of the four signed coordinate directions.
Indeed $r^j\ge \e^{-1}$. At these positions realise $R_j$ by using
an independent fair bit with probability $2p_j$ and otherwise taking
one. Since $p_j\gg 1/\log N$ at these positions, the number of
active bits has mean $\gg N/(\log N)^2$ and variance bounded by its
mean. Except with probability $O((\log N)^2/N)$ at least
$c' N/(\log N)^2$ are active.

Condition on the activations and all variables except the active fair
bits. For $m$ such bits the subsets giving a projected sum in an interval
of length $c/2$ form an antichain. A uniform random permutation has at
most one of these subsets as an initial segment, so the conditional
probability is at most
$\binom m{\lfloor m/2\rfloor}2^{-m}\ll m^{-1/2}$.
Covering the interval $[-N^{1/4},N^{1/4}]$ gives
\[
                  \Prb(\zeta\in E_N(R))
                  \ll N^{-1/4}\log N.
\]
The estimate is uniform in $\zeta$. By summation and Markov's inequality
the probability of violating the claim is $O(N^{-1/8}\log N)$,
summable along the stated sequence.
\end{proof}

\begin{lem}\label{l:list}
For dyadic $N\ge16$ there are sets
$\mathcal B_N\subset\{-1,0,1\}^{N/16}$ independent of $R$ with
\[
                       \log\#\mathcal B_N=O(N^{7/8}\log N)
\]
such that whenever $|E_N(R)|\le N^{7/8}$ and a ternary string $x$
satisfies $|(R*x)_i|\le3$ for $0\le i<N$, the first $N/16$ entries of
$x$ belong to $\mathcal B_N$.
\end{lem}
\begin{proof}
Take the circular convolution $y$ of $(r^jR_j)_{0\le j<N}$ with
$z=(r^jx_j)_{0\le j<N}$. For $0\le i<N$ we have
\[
        y_i=r^i(R*x)_i+r^{N+i}
            \sum_{\substack{j+k=N+i\\0\le j,k<N}}R_jx_k .
\]
The second term is at most $Nr^N=1$ in absolute value. Hence
$\|y\|_2\le4\sqrt N$. With
$\widehat z(\zeta)=N^{-1/2}\sum_j z_j\zeta^j$, we have
\[
                 \widehat y(\zeta)=R_{<N}(r\zeta)\widehat z(\zeta).
\]
Set $\widehat z$ to zero outside $E_N(R)$. Parseval bounds the error
in Euclidean norm by $N^{-1/4}\|y\|_2\le4N^{1/4}$. Invert the transform,
take real parts, retain the first $N/16$ coordinates and multiply them
by $r^{-i}\le N^{1/16}$. This gives a point of norm at most $N^{9/16}$
in a real subspace of dimension at most $2|E_N(R)|$, within
$4N^{5/16}$ of the required ternary string.

For the list, take \emph{all} subsets of $\Om_N$ of size at most
$N^{7/8}$. There are at most $(N+1)^{O(N^{7/8})}$ choices. The
subspace for each choice is fixed by the four linear operations just
described. A unit net of its ball of radius $N^{9/16}$ needs at most
$(1+2N^{9/16})^{2N^{7/8}}$ points, by disjoint half-balls. Include all
ternary strings within $1+4N^{5/16}$ of a net point. At each point these
strings have pairwise Hamming distance at most $O(N^{5/8})$, by
squaring the Euclidean distance. Relative to any one of them, this allows
at most $(3N)^{O(N^{5/8})}$ possibilities. Multiplication gives the
claimed bound, independently of the mask.
\end{proof}

\section{The third nonzero control difference}\label{s:third}

\begin{proof}[Proof of Proposition~\ref{p:mask}, part (iii)]
For dyadic $t\to\infty$ put $A_t=a(\e^t)$. Choose a power of two $N$
with
\[
                   t A_t\le N<2t A_t .
\]
We work simultaneously with all possible first three nonzero indices
\[
                         0\le p<q<k<\e^{2t}.
\]
Suppose $|(R*b)_i|\le1$ for $0\le i<k+N$. Restart the string at its
third nonzero index, setting $x_j=b_{k+j}$. Since the first two
nonzero entries give a total contribution bounded by two,
\[
             |(R*x)_j|\le3\qquad(0\le j<N).
\]
On the frequency event of Lemma~\ref{l:freq} the initial $N/16$
entries of $x$ must therefore come from the list of Lemma~\ref{l:list}.

Fix $p,q,k$, the first two signs, and any one list entry with $x_0\ne0$.
For $k<i<k+N/16$ in one fixed residue class modulo four different
from $p,q,k$ modulo four, all three indices
\begin{equation}\label{eq:triple}
                         i-p,\quad i-q,\quad i-k
\end{equation}
are random positions. Retain at least $cN$ of these triples pairwise
disjoint. This is possible for large $N$ since a triple meets at most
six others. Reveal all bits outside the retained triples first, and
then the triples in increasing order of $i$. When revealing a triple,
the value
\[
       (R*b)_i=b_p R_{i-p}+b_q R_{i-q}+b_k R_{i-k}
                      +\sum_{j=k+1}^i b_jR_{i-j}
\]
has its last sum already determined. Indeed $i-j<i-k$, whereas
the least index in each later triple exceeds $i-k$.

The maximum and minimum over the three fresh bits differ by three,
so at least one assignment violates the bound one. Each index in
\eqref{eq:triple} is at most $\e^{2t}+N\le\e^{3t}$.
Every assignment thus has conditional probability at least
$(2+A_t^{1/4})^{-3}\gg A_t^{-3/4}$. The probability of passing
all retained tests for this fixed entry is at most
$\exp(-c_1 N A_t^{-3/4})$. We made this estimate before
imposing any event on the frequencies. We use the frequency bound
only to justify the list.

The probability that some listed entry passes all its tests is at most
\[
   4\exp\big(6t+O(N^{7/8}\log N)-c_1 N A_t^{-3/4}\big).
\]
Indeed $A_t\ll\log t$, $N^{7/8}\log N=o(N A_t^{-3/4})$ and
$N A_t^{-3/4}\ge t A_t^{1/4}$. The bound is summable.
Combining the two almost sure conclusions, for every sufficiently
large dyadic $t$ no such triple can survive to $k+N$.

For $\e^t\le n<\e^{2t}$ one has $N\le 2a(n)\log n$. A third
nonzero index below $n-2a(n)\log n$ would survive to $k+N$,
a contradiction. This proves \eqref{eq:finite}. Keeping $k$ fixed
and letting $n$ tend to infinity proves \eqref{eq:thin}.
\end{proof}

\section{The geometry of a formal fibre}\label{s:fibre}

Fix a mask given by Proposition~\ref{p:mask}. If $\Pi(X)=\Pi(Y)$,
then for $b_i=v_i(X)-v_i(Y)$
\begin{equation}\label{eq:conv}
                 (R*b)_i=u_i(Y)-u_i(X).
\end{equation}
Thus the two control strings differ at at most two positions, and a
control prefix determines the ordinary prefix of the same length
in a fixed fibre.

If there are two changes, their signs are opposite. Indeed, two entries
of the same sign would give an absolute convolution value of two at
any position where the corresponding two translates of $R$ are both
one. Such positions have density one. Write the changes as $+1,-1$
at $i<j$, after interchanging $X,Y$ if necessary. At $j$ the address $Y$
has a control, so $u_j(Y)=0$. By \eqref{eq:conv},
$R_{j-i}=-u_j(X)\le0$. Thus $R_{j-i}=0$.

\begin{lem}\label{l:star}
In each nonempty formal fibre there is a binary string $B$ such that
every control string is obtained from $B$ by changing at most one bit.
The set of positions where such a change occurs is a clique in the
zero-gap graph on $\Nn$.
\end{lem}
\begin{proof}
If no pair differs at two positions, take any control string in the
fibre for $B$. Otherwise fix two addresses $X,Y$ with changes at $i,j$.
Suppress the distinction between an address and its control string
in the rest of the argument, which is valid by \eqref{eq:conv}.
If some $Z\ne X$ agrees with $X$ at $i$, it must agree with $Y$ at
$j$. Otherwise $Z$ differs from $Y$ at both positions and so equals
$X$ everywhere. If also some $W\ne X$ agrees with $X$ at $j$, then
$W$ agrees with $Y$ at $i$. Now $Z-W$ has two changes of the same
sign, which was excluded above. Consequently one of $i,j$ is changed
from $X$ in every other string. Flip that bit of $X$ to obtain $B$.
The string $B$ need not itself occur. Distinct changed positions
give two strings differing there, so the gap is a zero of $R$.
\end{proof}

No infinite clique exists. Otherwise infinitely many positions have
the same residue modulo four. For any two $p<q$ of them,
\eqref{eq:third} applies to arbitrarily large $r$ among them, which
contradicts $L(r-q)\to\infty$. All formal fibres are therefore finite.

\begin{prop}\label{p:count}
The maximum number of different length-$n$ prefixes in a formal fibre
is $1+\omega(\Gamma_n)$, and this quantity is comparable to $g(n)$.
\end{prop}
\begin{proof}
Lemma~\ref{l:star} and the prefix consequence of \eqref{eq:conv} give
the upper bound. Conversely, take any clique $C$ in $\Gamma_n$.
The address taking the letter $0$ on $C$ and the ordinary $1$ elsewhere
has no controls. For each $p\in C$ add a single control at $p$ and
change the ordinary digits at $i\notin C$ to $1-R_{i-p}$. On $C$ all
$R_{i-p}$ vanish, including the term with $i=p$, so all $|C|+1$ outputs
agree. Their length-$n$ prefixes differ.

For the growth lower bound, use all multiples of $L(n)$ in $[0,n)$.
Their number is at least $n/L(n)\ge g(n)/2$ for large $n$.
For the upper bound split any clique into four classes modulo four.
In a class of positive diameter $d$, all points are congruent modulo
$L(\lceil d/2\rceil)$. Indeed every point is at distance at least
$\lceil d/2\rceil$ from at least one endpoint, and the endpoints are
congruent. The class has size at most
\[
          1+d/L(\lceil d/2\rceil)\le 1+2g(n).
\]
This also bounds a singleton. Summation proves the assertion.
\end{proof}

\section{Exact multiplicity with freely chosen digits}\label{s:guards}

A witness to a large fibre need not exclude further addresses. We now
arrange exact multiplicity, leaving almost all digits free.

\begin{prop}\label{p:guards}
For every nonempty finite clique $C\subset\Nn$, choose any $p\in C$.
There is a set of positions of density zero and a choice of letters
there such that every filling of the remaining positions is in a formal
fibre of size exactly $|C|$. Its control letter on $C$ occurs only at
$p$. For every $q\in C$ the fibre contains a word with its control on
$C$ at $q$ and zeros elsewhere on $C$.
\end{prop}
\begin{proof}
Put
\[
                   D=\{n:R_{n-i}=1 \text{ for every } i\in C\}.
\]
Then $D$ has density one and is disjoint from $C$. Choose a set of
markers $B\subset D$ of density zero meeting the following requirements.
\begin{enumerate}
\item For each $i\ge0$ there is $n\in B$ with $n>i$ and $R_{n-i}=1$.
\item For $i\ne j$ with $j\notin C$ there is $n\in B$ greater than
both $i$ and $j$ with $R_{n-i}=1$ and $R_{n-j}=0$.
\end{enumerate}
For the first use density one, and for the second use
Proposition~\ref{p:mask}(ii) with $A=C\cup\{i\}$ and $q=j$.
Enumerate the requests, choosing the $\ell$-th marker at an
increasing position beyond $\ell^2$.

Fix any common letters on $D$, requiring $\markd$ on $B$.
For each $q\in C$ form $X^q$ as follows. On $C$ put $\markd$ at $q$
and $0$ elsewhere. On $D$ use the common letters. At every remaining
position $n$ use the ordinary digit $1-R_{n-q}$. These words have
equal output. Apart from the common contribution of controls on $D$,
one compares $u_n(X^q)+R_{n-q}$, which is zero on $C$, independent
of $q$ on $D$, and one elsewhere.

Compare any other address in the fibre with $X^p$. A single control
change at $i$ is impossible. At the corresponding first kind of marker
both words have a control, whereas \eqref{eq:conv} demands an ordinary
difference of absolute value one. The second kind of marker excludes
two changes with at least one position $j$ outside $C$, by taking the
other position for $i$. Two changes in $C$ have opposite signs. Hence
they simply move the control from $p$ to another position in $C$.
By \eqref{eq:conv} the entire address is the corresponding $X^q$.
All positions outside $D\setminus B$ are fixed in $X^p$, proving
the assertion.
\end{proof}

\section{Evaluation on the real line}\label{s:real}

\begin{lem}\label{l:eval}
Fix any binary $R$. Outside a Lebesgue null set of $\lambda\in(0,1/7)$,
simultaneously for all pairs of infinite addresses,
\[
                     \pi(X)=\pi(Y)\quad\Longleftrightarrow\quad
                     \Pi(X)=\Pi(Y).
\]
In any compact interval $[a_0,b_0]\subset(0,1/7)$ the exceptional
set has packing dimension at most $\log 7/\log(1/b_0)$.
\end{lem}
\begin{proof}
Formal equality implies equality after evaluation. Each nonzero
difference $G=\Pi(X)-\Pi(Y)$ is analytic in the unit disc. Each of its
real zeros $\lambda$ satisfies, for some positive integers $k,h$,
\[
           G^{(k-1)}(\lambda)=0,\qquad |G^{(k)}(\lambda)|\ge1/h .
\]
Work on $[a_0,b_0]$ for fixed $k,h$. Truncate $U_X-U_Y$ and
$V_X-V_Y$ before position $n$, keeping $R$ unchanged, and call the
resulting function $G_n$. There are at most $7^n$ choices since each
difference of digit pairs is zero or one of six oriented differences.
Uniformly over all addresses, for each fixed $l\ge0$,
\[
            \|G_n^{(l)}-G^{(l)}\|_\infty
                   \le C_{a_0,b_0,l}\, n^l b_0^n
\]
by the geometric tail estimate and the product rule. The derivatives
$G_n^{(k+1)}$ are bounded uniformly as well.

Partition the compact interval into a fixed number of intervals so
short that $G_n^{(k)}$ varies by at most $1/(4h)$ on each of them.
If one contains any of the indicated zeros of any extension of
$G_n$, then $|G_n^{(k)}|\ge1/(2h)$ throughout it for all large $n$.
By the mean value theorem, all such zeros there lie in an interval
of length $O_{a_0,b_0,k,h}(n^{k-1}b_0^n)$ since $G_n^{(k-1)}$ is
small at each of them. Thus $O(7^n)$ intervals of this length cover
the set for the fixed $k,h$. Their total length tends to zero, and
successive lengths have ratio tending to $b_0$, which gives the stated
upper bound even for upper box dimension at fixed $k,h$.
Use countable stability of packing dimension and exhaust $(0,1/7)$
by compact intervals for the null-set assertion.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{t:main} and~\ref{t:growth}]
Choose $R$ as in Proposition~\ref{p:mask} and $\lambda$ as in
Lemma~\ref{l:eval}. The conclusions on finiteness and level counts
follow from Section~\ref{s:fibre}. A finite exact overlap is impossible.
Two compositions of equal ratio have equal length, and one could
concatenate either of two coincident words repeatedly, yielding
infinitely many addresses for one point.

We give elementary dimension arguments to keep the proof independent
of quantitative separation theorems. Let $\mu$ be uniform Bernoulli
measure on $\Sig$. Write $\sigma$ for the left shift and let
\[
              d(X)=\dist\big(\pi(X),\bigcup_{a\ne X_0} f_a(K)\big).
\]
If $d(\sigma^j X)=0$, one can change the tail starting at $j$ to a
different tail with the same image and different first letter. Distinct
such $j$ give distinct alternatives. Every orbit therefore hits
$\{d=0\}$ only finitely often. Shift invariance and bounded convergence
applied to the time averages show that $\mu\{d=0\}=0$. Its countably
many inverse images also have measure zero, giving $\nu(K_1)=1$.

For small $\eps>0$ choose $c>0$ so that $\mu\{d\le c\}<\eps$.
By the ergodic theorem almost every address has at most $2\eps n$
bad positions $j<n$ with $d(\sigma^j X)\le c$, for every sufficiently
large $n$. Restrict $\mu$ to a positive-measure set where this holds
from a common index onwards. For an interval of length $c\lambda^n$
choose one witness in the restricted set for every distinct length-$n$
prefix mapping into the interval. Two witnesses with the same bad
positions and the same letters there must have the same prefix.
Otherwise, after removing a common prefix of length $j<n$ before
the first difference, their images are at distance at most
$c\lambda^{n-j}\le c$, impossible at a good position. Thus the
image of the restriction gives the interval mass at most
\[
           3^{-n}\sum_{i\le2\eps n}\binom ni 3^i
                  \le 3^{-n}\exp(o_\eps(1)n+o(n)),
\]
where $o_\eps(1)$ tends to zero with $\eps$. The mass distribution
bound and then $\eps\downarrow0$ give the lower dimension $s$ for
$K$. The argument applies inside the inverse image of any Borel set
of positive $\nu$-measure. The reverse bound follows from the
$3^n$ cylinders of diameter $\lambda^n\diam K$.

For $m\ge1$ take $C=\{0,L(n),\ldots,(m-1)L(n)\}$ with $n$ large
enough that $(m-1)L(n)<n$. Use $p=0$ in
Proposition~\ref{p:guards}. The image $H_m$ of all the corresponding
fillings is compact, lies in $K_m$, and if $m\ge2$ also lies in
$f_0(K)\cap f_{\markd}(K)$. Let $F$ be the set of changes to real
output obtained by freely replacing the prescribed digits at the
density-zero positions. Since all maps have the same ratio, the
change is independent of the free digits. Hence
\[
                           K\subset H_m+F .
\]
There are $3^{o(n)}$ possible partial changes up to position $n$ and
the tails are $O(\lambda^n)$. Thus $\du F=0$.
Covering $F$ at the scale of each interval in a Hausdorff cover of
$H_m$ gives $\dimH K\le\dimH H_m+\du F$, as desired.

To check the critical measure, take $m$ level-$n$ cylinders through
one point and put $D=\diam K$. They fit together in an interval of
length $2D\lambda^n$. Cover this cluster and repeat the procedure in
each remaining cylinder, stopping after $j$ rounds with a cover of
the remaining pieces by their hulls. With $b=1-m/3^n$ the total
$s$-cost is at most
\[
            (2D)^s3^{-n}\sum_{i=0}^{j-1} b^i+D^s b^j.
\]
One can first apply the cover inside every cylinder of an arbitrarily
large common level without changing its total cost. Letting $j$ and
then $m$ tend to infinity proves $\Hs^s(K)=0$.

Finally, for a two-map system with distinct hull endpoints, the two
images of the hull must each touch one of these endpoints. If their
lengths sum to less than the hull length, there is no branching. If
the sum equals the hull length, they meet only at the common endpoint
of the two subintervals. The tails there start from hull endpoints
with unique codings, so the multiplicity is at most two. If the sum
is larger, the hull is the attractor. The interior of the overlap
contains an interval $J$ open in the line. For each $n$ the union of
$f_w(J)$ over words of lengths at least $n$ is open and dense in the
hull, by shrinking of cylinders. A point common to these dense open
sets has branching prefixes of unbounded length, which is impossible
for a finite set of addresses. A singleton attractor is immediate.
This proves minimality.
\end{proof}

\section{What finite agreement can detect}\label{s:cut}

A formal equality is stronger than equality of two evaluations up to
a small error. We record how far a \emph{finite} formal test goes,
including a limitation on this test. Say two outputs agree to order $n$
if their coefficients at $0,\ldots,n-1$ agree. For $\ell\le n$ let
$J(n,\ell)$ be the maximum number of different length-$\ell$ address
prefixes among words having any one common output to order $n$.

\begin{prop}\label{p:trim}
In Theorems~\ref{t:main} and~\ref{t:growth}, for every prescribed
nondecreasing $a\to\infty$ one can arrange, for all large $n$,
\[
        J(n,\ell)=M_\ell\qquad
        (0\le\ell\le n-(2a(n)+C)\log n)
\]
with an absolute $C$. Moreover
$M_n\le J(n,n)\le M_n n^{o(1)}$.
\end{prop}
\begin{proof}
In the random construction of Proposition~\ref{p:mask} impose the
following additional almost sure property. For every sufficiently
large $n$ and all $0\le p<q<n$ there is an $i$ with
\[
             q<i\le q+C\log n,\qquad R_{i-p}=R_{i-q}=1 .
\]
Indeed choose $i$ in a residue class avoiding $p,q$ modulo four and
keep disjoint pairs, at least $cC\log n$ for large $n$.
The failure probability is at most $(1-1/4)^{cC\log n}$ for a fixed
pair of shifts. Summation over all $p,q,n$ is finite for large $C$.

In a class agreeing to order $n$, each pair of controls has at most
two changes in the first $n-2a(n)\log n$ positions by
\eqref{eq:finite}, with positions indexed from zero as there. If two
are visible before $\ell$, the extra property tests their signs
before any third change. The zero-gap test uses only coefficients
through the second change. Thus the proof of Lemma~\ref{l:star} on
length-$\ell$ strings gives $J(n,\ell)\le1+\omega(\Gamma_\ell)$.
Equality is realised even by full formal fibres.

We may use $a(n)\le1+\log(1+\log n)$ throughout. Choose
$u=\lceil(2a(n)+C)\log n\rceil$. Within one length-$(n-u)$ prefix
class the remaining words agree to order $u$ after removing the
prefix, by linearity. Hence
\[
                 J(n,n)\le M_{n-u}J(u,u)\le M_n J(u,u).
\]
One more application gives $J(u,u)\le M_u 3^{O((1+\log u)^2)}
=n^{o(1)}$ by $M_u\le u+1$. The reverse inequality is immediate.
\end{proof}

\begin{prop}\label{p:sharp}
For any binary mask whose ones have density one, the loss
$2a(n)\log n$ in \eqref{eq:finite} cannot be replaced by any fixed
multiple of $\log n$. For the masks above with
$g(n)\ge n^\delta$ eventually for some $\delta>0$, this obstruction
can be realised by actual pairs of addresses agreeing in formal output
to order $n$. For any fixed $B>0$ and arbitrarily large $n$ such
pairs already have three control differences before $n-B\log n$.
Their real outputs are $O_\lambda(\lambda^n)$ apart, yet those
two shorter prefixes admit no extensions to a common point at any
of the good parameters of Lemma~\ref{l:eval}.
\end{prop}
\begin{proof}
Take $m$ large and $l=\lceil(2B+2)\log m\rceil$. Let $C_m$ be
all positions in $[0,m)$ for the first assertion, and all multiples
of $L(m)$ there for the second. In either case $|C_m|\gg m^\eta$
for some $\eta>0$. Average over $m\le k\le2m$ and $p\in C_m$
the number of zeros in
\[
                     (R_{k-p+j})_{0\le j<l}.
\]
For fixed $p,j$ the average of the zero indicator over $k$ is $o(1)$
uniformly, since all indices are in $[1,3m]$ for large $m$.
Thus for some $k$ at least half the words have at most $\eps_m l$
zeros with $\eps_m\to0$. The number of different such binary
strings is $\exp(o(l))=m^{o(1)}$, by the binomial bound.
There exist $p<q$ in $C_m$ giving the same word.
For $b$ with generating polynomial $z^p-z^q+z^k$, put $n=k+l$.
Before $k$ the convolution is a difference of two bits, and from
$k$ to $n-1$ it is $R_{i-k}$. This proves the first assertion.

In the second case $R_{q-p}=0$. The convolution vanishes at $p,q,k$,
so at these three positions use a control versus a zero with the
indicated sign. Elsewhere before $n$ choose ordinary digits solving
\eqref{eq:conv}, and take both tails zero from $n$ on.
Every remaining coefficient difference has absolute value at most
three, giving the real estimate. Finally $k<n-B\log n$ for large $m$.
The three visible changes exclude a common extension by
\eqref{eq:thin} and Lemma~\ref{l:eval}.
\end{proof}

Proposition~\ref{p:sharp} concerns the detection of a third change.
It does not assert strict inequality in the count of
Proposition~\ref{p:trim} at any shorter loss. Neither finite test
identifies arbitrary close real outputs with matching formal
coefficients.

\section{Prescribing the size of the countably infinite stratum}
\label{s:infinite}

We now prove Theorem~\ref{t:infinite}. The graph is allowed an
infinite clique. We keep \eqref{eq:thin} and the finite patterns, but
replace the density-one requirement by two different densities of
zeros. The issue is to retain both densities after intersecting
infinitely many translates.

\subsection{A mask with common zeros}

Put $c_0=0$ and, for $j\ge1$, put
\[
         c_j=2^{4^j},\qquad b_j=c_j^{3/4},\qquad d_j=c_j^{1/2}.
\]
Let $P'$ consist of all positive differences $c_j-c_i$. These are
multiples of four, and up to $n$ there are $O((1+\log\log n)^2)$
of them since $c_j-c_i\ge c_j/2$ for $i<j$.
Put $C=\{0,c_2,c_4,\ldots\}$. Write $\underline d,\overline d$ for
lower and upper natural density.

\begin{lem}\label{l:texture}
There is a binary $R$ vanishing on $P'$ and satisfying \eqref{eq:thin}
such that the following properties hold.
\begin{enumerate}
\item Every prescribed binary pattern on finitely many distinct
translates $R_{n-i}$ occurs at arbitrarily large $n$. For every
fixed finite set of translates the values are all equal on a set
of density one.
\item With
\[
 Z=\{n\ge0:R_n=0\},\qquad
 E=\{n\notin C:R_{n-p}=0\text{ for all }p\in C\}\subset\Nn ,
\]
one has $E\subset Z$, $\overline d(Z\setminus E)=0$ and
$\underline d Z=\alpha$, $\overline d Z=\beta$.
Moreover $E$ contains every $c_j$ of odd index.
\end{enumerate}
\end{lem}

\begin{proof}
First form a deterministic string $T$. On $[b_j,b_{j+1})$ put
\[
       T_i=0\quad\Longleftrightarrow\quad
       i\bmod d_j<\lfloor\gamma_j d_j\rfloor,\qquad
       \gamma_j=
       \begin{cases}\alpha&j\text{ odd},\\ \beta&j\text{ even}.\end{cases}
\]
Use zeros before $b_1$, including all nonpositive positions.
In any initial part of a block ending at $n$ the zero count differs
from $\gamma_j$ times its length by $O(d_j+n/d_j)$. This is $o(n)$
uniformly for $b_j\le n\le b_{j+1}$. Since $b_{j+1}/b_j\to\infty$,
the densities at successive block ends tend alternately to $\alpha$
and $\beta$. Inside a block the density is within $o(1)$ of a convex
combination of its starting density and $\gamma_j$. The number of
transitions of $T$ up to $n$ is $o(n)$, so any finitely many fixed
translates coincide on a set of density one.

Consider within $[b_j,n)$, $n\le b_{j+1}$, a zero of $T$ that is
lost after some shift by $p\in C$, meaning $T_i=0$ and $T_{i-p}=1$.
All shifts from indices less than $j$ together can affect at most
\[
                        O((1+n/d_j)c_{j-1})
\]
positions, within $c_{j-1}$ of the start of the block or of a
transition. This bound is $o(n)$ since $c_{j-1}=c_j^{1/4}$ for $j\ge2$.
The shift by $c_j$ preserves the residue modulo $d_j$. It can lose a
zero only on $[c_j,c_j+b_j)$, a cost of at most $b_j=o(c_j)$ and
incurred only for $n>c_j$. All later shifts land at negative indices.
Thus the loss is $o(n)$ uniformly on partial blocks. Summing the
corresponding bounds for preceding complete blocks costs $o(b_j)$
since the block endpoints grow at least geometrically.

Set $R_i=0$ on $P'$ and for $i\le0$. Elsewhere independently flip
$T_i$ with probability $p_i=(2+\log(i+1))^{-1}$. Up to $n$ the expected
number of flips is $O(n/\log n)$, by splitting at $\sqrt n$.
The variance is bounded by the mean. Chebyshev's inequality along
powers of two and monotonicity between them give an almost sure bound
$O(n/\log n)$ on the number of changes, including the forced zeros.
Adding \emph{all} the right shifts by $C$ still costs only
$O((1+\log\log n)n/\log n)=o(n)$ positions up to $n$. This proves the
density assertions. If $j$ is odd, all positive $c_j-p$, $p\in C$,
are forced zeros and $c_j\notin C$.

For a pattern of size $h$, avoid the finitely many relevant translates
of $P'$ and take a positive lower density of disjoint trials. Each has
probability $\gg_h(\log n)^{-h}$ of success, which proves the first
assertion on patterns almost surely. To check \eqref{eq:thin},
Lemma~\ref{l:freq} applies as before. The inactive fair bits are now
fixed to the corresponding entries of $T$, and the nonmultiples of
four are all available. For fixed first three indices $p<q<k$ run
the test of Section~\ref{s:third} as $N$ goes to infinity through powers
of two. Each fresh triple assignment has probability
$\gg(\log N)^{-3}$ for $N>k$. The union bound for the list is now
\[
              4\exp\big(O(N^{7/8}\log N)-c N/(\log N)^3\big),
\]
which is summable. Taking the countable union over $p,q,k$ proves
the infinite implication claimed here.
\end{proof}

\subsection{Centres of infinite stars}

Fix this $R$ and a good parameter of Lemma~\ref{l:eval}. The argument
preceding Lemma~\ref{l:star} only needs joint occurrences of two ones.
Thus every fibre still lies in a control star, and is at most countable.
In an infinite fibre, control changes along any sequence of distinct
leaves escape to infinity. The limit control string is the centre,
which determines all ordinary digits by \eqref{eq:conv}. Compactness
of the fibre gives this centre as an actual address, and all leaves
are isolated by their changed digit. This proves the assertion on
accumulation points.

The natural measure is still carried by uniquely coded points.
There are only countably many possible nonzero control differences,
each with one or two nonzero entries. For any fixed one, the pattern
property makes its convolution nonzero at infinitely many positions.
At each, \eqref{eq:conv} prescribes the ordinary bit of the first
address, an event of uniform Bernoulli probability at most $2/3$.
Independence and a countable union prove the assertion. The dimension
proof in Section~\ref{s:real} now applies, as does the proof of vanishing
$\Hs^s$ once we have unbounded multiplicity.

For every finite $m$ take a clique of size $m$ from $C$ including
zero. In Proposition~\ref{p:guards} let $D$ consist of all positions
outside this finite clique where the corresponding translates of
$R$ all agree, including agreement at zero. This set has density one
by Lemma~\ref{l:texture}. Both types of marker can be chosen where
all the clique translates are one, by the finite pattern property.
On the enlarged $D$, common letters still give common output since
the translates agree. The same exclusion of additional addresses
and the dimension argument in Section~\ref{s:real} prove the finite-stratum
conclusions.

For an infinite fibre compare its centre with a leaf at position $p$.
At each $i$ with $R_{i-p}=1$ their ordinary digits must differ, and
the sign of the control change determines both letters. Thus, for
each fixed $p$ and sign, centre addresses are free only on a translate
of $Z$ and finitely many initial positions. Counting length-$n$
prefixes along the lower density subsequence gives a Hausdorff
dimension bound $\alpha s$ on their images. Using the upper density
gives an upper box bound $\beta s$. Countable stability of Hausdorff
and packing dimensions gives the desired upper bounds on $K_{\aleph_0}$.

For the lower bounds put zero on $C$, arbitrary letters on $E$ and
ordinary ones everywhere else. Let $H$ be the compact image of these
fillings. For every $p\in C$ change the zero at $p$ to a control and
the ordinary digits outside $C\cup E$ to $1-R_{i-p}$. The output
does not change since $R_{i-p}=0$ on $C\cup E$. This gives infinitely
many addresses. Also $E$ is infinite, so $H$ has cardinality continuum
by countability of the fibres.

As before, $K\subset H+F$, with $F$ accounting for changes off $E$.
We have $\du F\le(1-\alpha)s$, hence $\dimH H\ge\alpha s$. Along a
subsequence with $|E\cap[0,n)|/n\to\beta$, the set $F$ has covers of
size at most $3^{(1-\beta+o(1))n}$ at scale $\lambda^n$. Since
$\dl K=s$, the sum inclusion gives $\du H\ge\beta s$. This same
estimate holds after specifying finitely many more free letters.
Every nonempty relatively open subset of $H$ contains one such
further restricted image. In any countable cover of $H$ by bounded
sets, the relative closures of the covering sets in $H$ therefore
include a set of upper box dimension at least $\beta s$, by the Baire
category theorem. Taking closures does not increase upper box
dimension, so the countable-cover characterisation gives
$\dimP H\ge\beta s$. This finishes the proof.

\clearpage
\appendix
\section{A deterministic three-map construction}\label{app:deterministic}

This appendix describes the independent construction used in the Lean proof
of the negative answer to Simon and Xiao's Question~5.1~\cite{SX}.
It replaces the random mask in the main paper by an increasing sequence
of finite exclusions. It also gives effective choices of the mask and of
a good real parameter, and a uniform estimate at small radii. These last
two observations are mathematical consequences outside the formal proof.

\subsection{Finite exclusions}

For a binary sequence $R$ with $R_0=0$ and a ternary string $b$ put
\[
             (R*b)_i=\sum_{j=0}^i R_{i-j}b_j.
\]
We want every $b$ with $|(R*b)_i|\le1$ for all $i$ to have at most
two nonzero entries. We shall preserve the values on $4\indN$ and
require that the changes to the rest have density zero.

\begin{lem}\label{switch}
Fix the first three nonzero positions $p<q<k$ of $b$ and their signs.
Given a binary mask, a frozen prefix $[0,m)$ and $d\in\N$, there is a
new mask and a cut $N>m$ such that no ternary $b$ of this type has
$|(R*b)_i|\le1$ for $0\le i<N$ with the new mask. The changes are off
$4\indN$, in $[m,N)$, and for every $l\in\indN$ the number of changes
before $l$, multiplied by $d$, is at most
$\min(N,l)-\min(m,l)$.
\end{lem}

\begin{proof}
Take an arbitrarily large integer $u$ with $u\ge72$ and
$10240u^{126}<2^u$. Put
\[
 N=u^{32},\quad T=u^{30},\quad H=u^{29},\quad K=u^{28},
 \quad D=u^8,\quad r=2^{-1/T}.
\]
We use $8K$ auxiliary bits and $H$ switches. Each switch controls three
mask entries. For a row $i$ choose $R_{i-p},R_{i-q},R_{i-k}$ so that
the signed sum of those three bits is either as large as possible or
as small as possible. Its two values differ by three. Use a residue of
$i$ modulo four outside the three residues of $p,q,k$. Keep the rows
in increasing order with spacing $4(k+1)$, and put the auxiliary bits
before the first triple, in positions congruent to one modulo four.
All these entries, including the row indices, fit in an interval of length
\[
                       W=4(8K+(k+1)H+1).
\]
Start at the first multiple of four at or after $m+dW$, and take
$u$ large enough that the interval ends before $T$. The count of
changes then satisfies the asserted inequality even at a cut within
the interval.

Given the auxiliary bits and $b|_{[0,T)}$, at most one switch vector can
pass all the tests. Indeed, read the rows in order. In row $i$, the terms
besides the three displayed positions use indices strictly below $i-k$.
All such entries have already been determined. Both extremes cannot
lie in the same translated interval of length two.

\paragraph{Choosing the auxiliary bits.}
For $z^N=1$ write $A(z)=\sum_{i<N}R_i r^i z^i$. Call a frequency quiet
if $|A(z)|<D$. For each switch vector choose the auxiliary bits to leave
at most $K$ quiet frequencies, as follows.
At a given frequency all $8K$ auxiliary contributions have modulus
at least $1/2$. For at least $2K$ of them the projection on one of the
four signed coordinate axes is at least $1/4$. Fix the other bits.
In any half-open interval of length $1/4$ the subsets giving a projected
sum in this interval form an antichain. Its size is at most
$\binom{2K}{K}$ by counting initial segments of permutations, and
\[
            \binom{2K}{K}2^{-2K}\le (K+1)^{-1/2}\le u^{-14}.
\]
The first inequality follows by induction, using the ratio of consecutive
central binomial coefficients. At most $8D+1$ intervals suffice. Thus
the average number of quiet frequencies over the auxiliary choices is
at most $N(8D+1)u^{-14}\le K$, as required.

\paragraph{The information cost of a surviving prefix.}
Suppose every assignment has a witness. For each of the $2^H$ switch
vectors take one auxiliary choice as above and one surviving $b$.
Write $B(z)=\sum_{i<N} b_i r^i z^i$ and
$Y(z)=\sum_{i<N}(R*b)_i r^i z^i$. Then
\[
           |A(z)B(z)-Y(z)|\le N^2 r^N\le1.
\]
Indeed the omitted triangle has at most $N^2$ terms of modulus at most
$r^N=2^{-u^2}$. Record the quiet frequencies and, there, the two
integer parts of the coordinates of $B(z)$ shifted by $N$. The number of
records is at most $(N(2N+1)^2+1)^K$, using a blank symbol for padding.

Compare any two systems of data with the same record, using primes
for the second one. At a quiet frequency $|B-B'|^2\le2$. Otherwise
$D|B-B'|\le |Y|+|Y'|+2$. In either case
\[
 D^2 |B-B'|^2\le 4|Y|^2+4|Y'|^2+8+2D^2.
\]
Summing and using Parseval and $D^2\le N$ gives
\[
              D^2\sum_{i<N} (b_i-b'_i)^2 r^{2i}\le18N.
\]
Two prefixes of length $T$ with the same record therefore differ in
at most $72N/D^2\le K$ positions. Choose one representative for each
record. Padding a list of positions and replacement trits costs at
most $(3T+1)^K$ choices. The representative need not obey the same
switches as the prefix being encoded.

The auxiliary bits, record and corrections determine $b|_{[0,T)}$
and hence the switches. But the number of possibilities is bounded by
\[
             2^{8K}\big((N(2N+1)^2+1)(3T+1)\big)^K
             \le(10240u^{126})^K<2^H,
\]
a contradiction.
\end{proof}

\subsection{One computable mask}

Set $L(i)=2^{2+\lfloor(\log_2 i)/2\rfloor}$ for $i\ge1$ and set
$R_i=0$ exactly when $L(i)$ divides $i$, with $R_0=0$. The zeros have
density zero since all but finitely many are divisible by any given
power of two. Their gaps tend to infinity: for any fixed power of two
all sufficiently large positive zeros lie in that grid.

Enumerate the signed triples and interleave requests for a zero surrounded
by ones to distance $j$, for $j=1,2,\ldots$. In stage $d$ use
Lemma~\ref{switch} with cost multiplier $d$ for a triple, or introduce a
single isolated zero off the grid, far enough beyond the old cut to obey
the same cost bound. In each case freeze everything up to the new cut.
The as yet untouched tail is always the initial one. A request for a
zero is fulfilled by choosing a sufficiently large gap between grid
zeros and freezing the whole neighbourhood of the new zero.

The cuts diverge. For $d\ge d_0$ the costs telescope, giving at most
$l/d_0$ further changes below $l$. Since $d_0$ is arbitrary, all
changes together have density zero. Every exclusion remains valid. The
isolated zeros give all the patterns required in the main paper:
for finite $A$ and $q\notin A$, translate an isolated zero to position
$n-q$ so that $R_{n-p}=1$ for every $p\in A$.

This procedure can be made computable. At each exclusion stage enumerate
the finite binary extensions respecting the cost, the fixed grid and
the old prefix. Test all ternary words of the specified type up to the
proposed cut, always taking the cut greater than $k$. One finite test
succeeds by the lemma. Thus no comparisons of approximate Fourier
coefficients are needed for the search. No useful time bound is implied.

The arguments for the star of controls and the markers in the main paper
now apply. The grid admits cliques of every finite size since
$n/L(n)$ tends to infinity. No infinite clique is possible. If
$p<q<r$ belong to the same residue modulo four in a clique, then
$L(r-q)$ divides both $r-q$ and $r-p$, so divides $q-p$. This rules out
arbitrarily large $r$ after a fixed pair.

\subsection{Choosing a real parameter}

For a word $X$ write $U_X,V_X$ for the ordinary and control series,
as in the main paper. Write $\Pi(X)=U_X+RV_X$ and
$\pi_x(X)=\Pi(X)(x)$. In the formal proof the following steps replace
the finite-order analytic argument in Section~7 of the paper.

For $a_j$ the coefficients of $\Pi(X)-\Pi(Y)$, put
\[
             J_k(a,x)=\sum_{j\ge k} a_j\binom jk x^{j-k}.
\]
The bound $|a_j|\le 2(j+2)$ suffices. The binomial identity
$\binom ji\binom ik=\binom jk\binom{j-k}{i-k}$ gives
$J_k(J_\bullet(a,x),h)=J_k(a,x+h)$ when $|x|+|h|<1$.
Absolute convergence follows by applying the same row identity to
$|a_j|,|x|,|h|$. If $a\ne0$ and $J_0(a,x)=0$ at $0<x<1/7$, some
$J_k(a,x)$ vanishes with $J_{k+1}(a,x)\ne0$. Otherwise translation
back by $-x$ would give $a=0$. Expanding at $x$, the linear term
of $J_k(a,x+h)$ is $(k+1)J_{k+1}(a,x)h$, and the remaining terms are
bounded by $C|h|^2$ for $|h|\le1/4$, by absolute summability at $1/4$.
Thus some positive integer $m$ satisfies
\[
        m|y-x|\le1\quad\Longrightarrow\quad |y-x|\le m|J_k(a,y)|.
\]
On $0<x\le b<r<1/7$, agreement of the first $n$ coefficients of
two differences implies that their $k$th jets differ by at most
$C_{k,b,r}r^n$. This follows by factoring $r^n$ out of the tail and
summing the binomial series at $b/r$. Fix $k,m$. Two such roots in
the same interval of length $1/m$ with the same first $n$ digit
differences therefore have distance at most $mC_{k,b,r} r^n$.
The seven choices of the digit difference at each step give a total
cover length $O_{k,m,b,r}((7r)^n)$. This proves simultaneous faithfulness
outside a null set. The multiplication of absolutely summable series
and convergence of the partial compositions give the stated coding by
the maps $z\mapsto xz$, $z\mapsto 1+xz$, $z\mapsto R(x)+xz$.

\paragraph{An effective consequence.}
For a computable binary mask, fix a nontrivial closed rational interval
$I\subset (0,1/7)$ and a positive rational $\delta<1$. There is a
computably presented Cantor subset of $I$ of length at least
$(1-\delta)|I|$ consisting entirely of faithful ratios. In particular
one can choose both the ratio and the translation computably.

Indeed, at stage $l\ge1$ exclude every root whose first $l$ formal
coefficients are not all zero. This set is compact by the compactness
of the pair space and continuity of evaluation. It is null by the
preceding argument. Its complement in $I$ is effectively open:
enumerate closed rational intervals on which the value stays away
from zero for every such pair. This is a semidecision using longer
truncations, the finitely many difference strings and the tail bound
$\sum_{j\ge n}2(j+2)(\sup I)^j$. Polynomial interval bounds on refined
rational subdivisions suffice since the required distance is positive.
In each parent interval, find at least two disjoint closed rational
subintervals of positive length, each at most half as long as the parent,
in this open set, retaining a fraction greater than $1-2^{-l}\delta$
in total. Such finite choices exist by inner approximation, followed by
subdivision and arbitrarily small shrinkage. The nested intersection
works, and always choosing the leftmost child produces a computable point.

\subsection{A uniform scale estimate}

Here is a second way to obtain the dimension lower bound which also
controls every small interval. For a homogeneous system with ratio
$x$, let $M_n$ be the largest number of level-$n$ cylinders containing
one point. Given $n$, there exists $\epsilon_n>0$ such that every
interval of length $\epsilon_n$ meets at most $M_n$ level-$n$ cylinders.
Otherwise a fixed collection of $M_n+1$ compact cylinders would meet
intervals of length tending to zero and hence would have a common point.
No uniform lower bound on $\epsilon_n$ as $n$ varies is needed.

An interval of length $\epsilon_n x^{(h-1)n}$ therefore meets at most
$M_n^h$ level-$hn$ cylinders, by pulling back in successive blocks of
length $n$. In the system proved in \F, $M_n\le n+1$. On any product
of addresses with letters fixed on a set of density zero, put independent
uniform letters at the other positions. Its image law $\nu'$ gives such
an interval mass at most
\[
                   (n+1)^h3^{-hn+o(hn)}
\]
as $h\to\infty$ with $n$ fixed. Interpolation between successive radii
and then choice of $n$ give, for every $\alpha<\log3/\log(1/x)$,
\[
                    \nu'(J)\le C_{\alpha,\nu'}|J|^\alpha
                    \qquad(0<|J|\le1).
\]
For each positive multiplicity the formal statement supplies a
compact subproduct whose image therefore has full dimension.
For multiplicity at least two this image lies in the intersection
of the first-level pieces labelled $0$ and $*$.

\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/43ba6db43e486dc40c7808957c4332596774aa90/finite-codings}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/43ba6db43e486dc40c7808957c4332596774aa90/finite-codings/Lean/FiniteCodingsStatement.lean}{Formal statements}}\par

\end{document}